\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Large matchings in Steiner systems of codimension one},
  pdfauthor={Emma Vine},pdfsubject={Design theory and extremal combinatorics},
  pdfkeywords={Steiner systems, quadruple systems, matchings, partial parallel classes}}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Prob}{\mathbb P}
\DeclareMathOperator{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\bOne}{\mathbf 1}
\newcommand{\ov}{\overline}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\cD}{\mathcal D}
\newcommand{\cV}{\mathcal V}
\newcommand{\cL}{\mathcal L}
\newcommand{\bd}{\tbinom d2}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pair}[2]{[#1,#2]_m}
\allowdisplaybreaks[1]

\begin{document}
\title[Large matchings in Steiner systems]{Large matchings in Steiner systems of codimension one}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{December 30, 2026}
\begin{abstract}
Every sufficiently large Steiner quadruple system has a matching
leaving at most four points uncovered, and just two suffice when
the order is $2\bmod 4$. More generally, fix $d\ge4$.
In every sufficiently large $S(d-1,d,n)$ we find
$\lfloor n/d\rfloor$ disjoint blocks if $n\bmod d\ge2$,
and at least $\lfloor n/d\rfloor-1$ otherwise.
We count matchings of size $k$ avoiding $r$ prescribed points.
For bounded $r$ and $n-r-dk\ge3$, their number is asymptotic to
$(n-r)_{dk}/(k!\,(d!\,(n+1-d))^k)$, uniformly in the system,
the prescribed points and $k$. When $n=dk+2$ and $r=0$ we obtain
upper and lower bounds within constant factors of this expression.
These results have been formally verified in Lean.
\end{abstract}
\maketitle
\section{Introduction}

How many points must one leave uncovered when choosing disjoint
blocks of a Steiner quadruple system? Every three distinct points
determine a fourth. This strong local condition still allows algebraic
constraints on the uncovered set. For instance, take as blocks the
four-element subsets of $\mathbb F_2^s$ with sum zero, for $s\ge2$. The points
outside any matching also sum to zero. Thus if four points are left,
they must themselves form a block. We show that in every sufficiently large quadruple
system one can leave four points if $4\mid n$ and two if
$n\equiv2\pmod4$, where $n$ is the number of points.

\subsection{Results}
A Steiner system $S(t,d,n)$ is a family $\mathcal B$ of $d$-subsets
of an $n$-set $X$ such that each $t$-subset belongs to exactly one
block. A matching, or partial parallel class, is an unordered
subfamily of pairwise disjoint blocks. Throughout,
\[
                 t=d-1,\qquad d\ge4 \text{ is fixed}.
\]
Given $D\subseteq X$ of size $r$, let $M(D,k)$ count matchings of
size $k$ disjoint from $D$. Call the $h=n-r-dk$ uncovered points
outside $D$ \emph{free}. Write $(a)_b=a(a-1)\cdots(a-b+1)$ and put
\[
        \cL(r,k)=\frac{(n-r)_{dk}}{k!\,(d!\,(n+1-d))^k}.
\]
There are $(n-r)_{dk}/(k!\,(d!)^k)$ ways to place $k$ disjoint
$d$-sets outside $D$. A uniformly random $d$-set in $X$ is a block with
probability $1/(n+1-d)$. Thus $\cL$ is the prediction obtained by
multiplying the individual probabilities.

\begin{theorem}\label{thm:three}
For every fixed $R$, uniformly over all $S(d-1,d,n)$, all sets $D$
with $r\le R$ and all $k\ge0$ with $h\ge3$,
\[
             M(D,k)=(1+o(1))\cL(r,k)\qquad(n\to\infty).
\]
\end{theorem}

\begin{theorem}\label{thm:two}
There is a constant $\delta_d>0$ such that, uniformly over all
$S(d-1,d,n)$ with $n=dk+2$ and $n$ sufficiently large,
\[
      \delta_d\,\cL(0,k)\le M(\varnothing,k)
                    \le (2+o(1))\cL(0,k).
\]
\end{theorem}

\begin{corollary}\label[corollary]{cor:size}
Every sufficiently large $S(d-1,d,n)$ has a matching of size
$\lfloor n/d\rfloor$ if $n\bmod d\ge2$ and of size
$\lfloor n/d\rfloor-1$ otherwise.
\end{corollary}
\begin{proof}
Take $D=\varnothing$. The proposed sizes leave at least three points
except at residue two, where \cref{thm:two} applies.
\end{proof}

The corollary gives the matching assertion of Kelly's
Conjecture~A~\cite[p.~25]{Kelly} for $t=d-1$, $d\ge4$. For each
fixed $d$ the finitely many smaller orders can be absorbed in the
constant in that conjecture. Its edge-colouring assertion remains
separate. We make no assertion about a perfect matching, about one
free point, or about prescribing additional uncovered points in
\cref{thm:two}. We do not know whether the factor two is sharp.

The quantifiers range over systems that exist. By Hanani's
quadruple system theorem~\cite[Section~3, p.~148]{Hanani}, the possible
orders $n\ge4$ for $d=4$ are $2,4\bmod 6$. In particular
$n=12a+10$ supplies arbitrarily large orders in \cref{thm:two}.
If $3\mid d$ and $n=dk+2$, the number of blocks
containing a fixed $(d-3)$-set would be $\binom{n-d+3}2/3$,
which is not an integer.

For completeness, \cref{thm:two} has instances of arbitrarily
large order for every fixed $d$ with $3\nmid d$. Put $a=n-d+1$.
The divisibility conditions for a design are
$j\mid\binom{a+j-1}{j-1}$ for $2\le j\le d$, by counting blocks
through $d-j$ points. They hold whenever $\gcd(a,d!)=1$, since
$j!\mid a(a+1)\cdots(a+j-1)$. Choose $a\equiv3\pmod d$ and
$a\equiv1\pmod p$ for primes $p\le d$ not dividing $d$.
The Chinese remainder theorem gives arbitrarily large such $a$,
and then $n\equiv2\pmod d$. Keevash's existence
theorem~\cite[Theorem~1.4 and its application on p.~2]{Keevash}
gives the systems for all sufficiently large orders so obtained.

\subsection{Previous work}
For quadruples, Gionfriddo~\cite[Theorem~2.1]{Gion} proved a lower bound of
$\lfloor(n+2)/6\rfloor$ disjoint blocks. For triples the problem
of a bounded number of uncovered points goes back to
Brouwer~\cite{Brouwer}. Montgomery~\cite[Theorem~1.6]{Mont}
proved that four suffice in every sufficiently large Steiner
triple system.

To compare bounds for general hypergraphs, observe that in our
systems the number $D_j$ of blocks through any $j$-set is
\[
 D_j=\frac{\binom{n-j}{d-1-j}}{d-j}\quad(1\le j<d),\qquad
 \frac{D_j}{D_{j+1}}=\frac{n-j}{d-j}\quad(1\le j<d-1).
\]
The simplicity hypothesis of Alon, Kim and Spencer~\cite{AKS}
requires $D_2\le1$, whereas here $D_2$ tends to infinity.
Kang, K\"uhn, Methuku and Osthus~\cite[Corollary~1.5]{KKMO}
give at most $n^{(d-2)/(d-1)-\eta_d}$ uncovered points for some
$\eta_d>0$. Using the higher codegrees, Gould and
Kelly~\cite[Theorem~1.14(i)]{GK} give $n^{1/2+\eps}$ for each
fixed $\eps>0$. Vu's result~\cite{Vu}, in the form given in
\cite[Theorem~1.2 and the following discussion]{GK}, also gives
$O_d(\sqrt n\log^{A_d}n)$ here. Indeed, take their $s=k=d-1$
and $x$ a small constant times $\sqrt n$. We use their account
of the exponent two in the codegree condition.

For counting, Tang and Zhao~\cite[Theorem~4.1]{TZ} give a general
upper bound. With $p=dk/n>0$ and
$(1+\bd D_2)/D_1=O_d(1/n)$, it gives
\[
 M(\varnothing,k)\le
 \left(\frac{D_1}{p e^{d-1}}\right)^k
 (1-p)^{-(n-dk)}
 \exp\big(O_d(n^{1-1/(d-1)})\big)
\]
with the continuous convention at $p=1$. By Stirling's formula
the logarithm of the first two factors differs from $\log\cL(0,k)$
by $O_d(\log n)$. Their near-spanning lower bounds concern Latin
squares and Steiner triple systems. Hou and Zhang~\cite[Theorem~1.1]{HZ}
count resolutions with high probability in the uniform random
design model for admissible orders divisible by $d$. Their deterministic
exchange hypothesis in \cite[Definition~2.1 and (H4)]{HZ} need not hold here.
In the binary example above, two unions of disjoint blocks cannot
differ by exchanging a single point for another.

\subsection{Why two free points are different}
We give a coefficient proof, developing the stationary direction
method for triples in~\cite{Vine}. We complete the block indicator
on tuples with repetitions so that every proper marginal is a product
measure. The repetitions are invisible to the squarefree coefficient
that counts matchings. A Gaussian integral reduces the calculation
to at most $(1+o(1))n$ nearly orthogonal directions. The constant
direction supplies the prediction $\cL$.

Each free point supplies a linear factor. Away from the constant
direction this factor has mean zero. Three such factors make the
contribution of each other direction $o(1/n)$ in units of $\cL$.
Two can leave a term on the scale $1/n$. To compute it we must keep every
power of one diagonal quadratic form. Its sum compensates exactly,
to first order, for the mass of repeated tuples in the completed
measure.

If the resulting terms almost cancelled the constant contribution,
almost $n$ directions would be close to signs after rotation. The
Steiner marginals then force exact balance and pairwise orthogonality.
For quadruples two such signs already contradict the order modulo
four. For larger blocks we compare the second moments on two points
and on the complementary $d-2$ points of a random block.

\section{A coefficient and its stationary terms}\label{sec:pairing}

\subsection{Two laws on ordered tuples}
Write $q$ for the uniform law on ordered blocks, so every proper
marginal is uniform without replacement. Indeed each ordered
$(d-1)$-tuple of distinct points has exactly one completion. Define
a symmetric weight on $X^d$ by
\[
 w(x)=\begin{cases}
  1 &\text{if some coordinates coincide},\\
  n+1-d &\text{if the coordinates are distinct and form a block},\\
  0 &\text{otherwise}.
 \end{cases}
\]
On each line the sum is $n$. Either the fixed entries already repeat,
or there are $d-1$ repetitions and one completion. Thus $w/n^d$
is a probability law whose proper marginals are independent uniform
draws. On distinct tuples this law equals $c_n q$, where
\begin{equation}\label{eq:mass}
       c_n=(n)_d/n^d=1-\bd/n+O_d(n^{-2}).
\end{equation}
On the complement it agrees with the product law.

Use the Euclidean norm on $\C^X$, with $\ip v z=\sum_i\ov v_i z_i$.
Let $c=n^{-1/2}\bOne$ and define
\[
 T(z_1,\ldots,z_d)=n^{-d/2}\sum_{x\in X^d}w(x)\prod_{j=1}^d z_j(x_j),
 \quad F(z)=T(z,\ldots,z),\quad L(z)=\ip c z.
\]
Every flattening of the tensor of $T$ into two nonempty groups of
slots has operator norm at most one. Before scaling, the nonnegative
matrix of size $a\times b$ has row sums $b$ and column sums $a$.
Apply Cauchy--Schwarz to each row and use $ab=n^d$. In particular
$|T(z_1,\ldots,z_d)|\le\prod_j\norm{z_j}$.

\subsection{The squarefree test}
Put $m=n-r=dk+h$ and $Q_D(z)=\prod_{i\notin D}\sqrt n\,z_i$.
For homogeneous polynomials of degree $m$ put
\[
 \pair{G}{P}=\frac1{m!}\sum_\gamma \gamma!\,G_\gamma\ov{P_\gamma}
   =\frac1{\pi^n m!}\int_{\C^X}G(z)\ov{P(z)}e^{-\norm z^2}\,dz.
\]
Here $dz$ is Lebesgue measure and the subscripts denote coefficients.
Integrating monomials one variable at a time gives the second equality
and hence unitary invariance. Our count is exactly
\begin{equation}\label{eq:pairing}
                  M(D,k)/\cL(r,k)=\pair{F^k L^h}{Q_D}.
\end{equation}
Indeed, only distinct letters occur in the test. Each matching has
$k!$ orders, $(d!)^k$ orders within blocks and $h!$ orders of the
remaining free points. The factors of $\sqrt n$ cancel, leaving
$k!\,(d!\,(n+1-d))^k h!/m!$ per matching.

\subsection{Directions}
A stationary direction is a unit vector $v$ with
\begin{equation}\label{eq:stationary}
 \lambda=F(v)>0,\qquad
 T(y,v,\ldots,v)=\lambda\ip v y\quad(y\in\C^X).
\end{equation}
The constant $c$ is one, with $\lambda=1$.
For each direction use the notation
\begin{gather*}
 u=\sqrt n\,v,\quad a_i=|u_i|,\quad
 \phi_i=u_i/a_i\ \ (a_i>0),\quad \phi_i=1\ \ (a_i=0),\\
 Z=\prod_{i\in X}\ov{u_i},\qquad U=\frac1n\sum_{i\in X}\phi_i^2,
 \qquad \tau=1-\lambda,\qquad C_d=\binom d2 .
\end{gather*}
The conjugation in $Z$ is important since the axis coordinate
is $\ip v z$. Both $|Z|$ and $|U|$ are at most one.

\begin{proposition}\label[proposition]{prop:formula}
For fixed $d$ and $R$ there are sets $\cV$ of stationary directions,
depending on the system, with $c\in\cV$ and
\[
 |\cV|\le(1+o(1))n,\qquad
 \max_{v\ne v'\in\cV}|\ip v{v'}|=o(1),\qquad
 \ip c v=0\quad(v\in\cV\setminus\{c\}).
\]
Here the maximum over an empty family is zero. Uniformly for $r\le R$,
\begin{equation}\label{eq:formula}
 \frac{M(D,k)}{\cL(r,k)}
 =\begin{cases}
 1+o(1)&h\ge3,\\[4pt]
 \displaystyle 1-\frac1n\sum_{v\in\cV\setminus\{c\}}
 \big(\lambda_v(1+C_d/n)\big)^k Z_v U_v +o(1)
                  &h=2,\ D=\varnothing.
 \end{cases}
\end{equation}
\end{proposition}

The first line proves \cref{thm:three}. Sections~\ref{sec:directions}
and~\ref{sec:localization} isolate the directions. Sections~\ref{sec:rows}
to~\ref{sec:diagonal} evaluate their contributions, proving
\cref{prop:formula}. We deduce \cref{thm:two} in \cref{sec:signs}.

\section{Selecting the directions}\label{sec:directions}

\begin{lemma}\label[lemma]{lem:cover}
Let $0<b<1/4$ and $0<\xi<1$. For all sufficiently small
$\eps>0$ depending on $b,\xi$, there is a family $\cV$ of
stationary directions including $c$, all with $\lambda\ge1-\eps$,
of size at most $(1+\xi)n$. Distinct members have inner products
of modulus at most $b$, and every member other than $c$ is
orthogonal to $c$. If $\norm z=1$ and $|F(z)|\ge1-\eps$, some
$v\in\cV$ satisfies $1-|\ip v z|\le4b$.
\end{lemma}

\begin{proof}
For $x=(i,y)$, where $y$ consists of $d-1$ letters, put
\[
 P_v(x)=\frac{\sqrt{w(x)}}{n^{(d-1)/2}}\,v_i,\qquad
 R_v(x)=\frac{\sqrt{w(x)}}{\sqrt n}\,\ov{\prod_{j=1}^{d-1}v(y_j)} .
\]
The two proper marginals give
\[
 \ip{P_u}{P_v}=\ip u v,\quad
 \ip{R_u}{R_v}=\ov{\ip u v}^{\,d-1},\quad
 \ip{R_v}{P_u}=T(u,v,\ldots,v).
\]
Each unit vector with $|F(v)|\ge1-\eps$ can be rotated so that
$F(v)$ is positive. Then $\norm{P_v-R_v}^2\le2\eps$.
For any two such unit vectors, with $t=|\ip u v|$, comparison of the
two inner products gives
\[
       t(1-t)\le t-t^{d-1}\le2\sqrt{2\eps}.
\]
Thus $t\le b$ or $1-t\le b$ if $4\sqrt{2\eps}\le b$.

Given $z$ as in the lemma, maximize $|F|$ over the compact cap
$\norm v=1$, $|\ip z v|\ge1/2$. By the dichotomy a maximizer lies
in its relative interior. Rotate it and differentiate the real part
of $F((v+ty)/\norm{v+ty})$ at $t=0$ for real $t$. Symmetry gives
the real part of \eqref{eq:stationary}, and replacing $y$ by $\ii y$
gives the imaginary part.

Consider a finite family of $J$ such stationary directions with
distinct overlaps at most $1/2$, hence at most $b$. Write
$G=\sum_{v,v'}|\ip v{v'}|^2$. By stationarity
$R_v-\lambda_vP_v$ is orthogonal to the range of $P$. Therefore
the Gram matrix of the $R_v$ dominates that of the $\lambda_vP_v$
in the positive semidefinite order. Taking traces of squares preserves
this inequality, since the trace of the product of two positive
semidefinite matrices is nonnegative. It follows that
\[
 (1-\eps)^4 G\le\sum_{v,v'}|\ip v{v'}|^{2(d-1)}
                      \le J+b^2G,\qquad J^2\le nG.
\]
The last bound is Cauchy--Schwarz on the at most $n$ nonzero
eigenvalues of the Gram matrix of the $v$. We may always decrease
$b$ before choosing $\eps$, ensuring
$(1+\xi)((1-\eps)^4-b^2)\ge1$. Thus $J\le(1+\xi)n$.

Choose a family of maximum cardinality containing $c$ under these
conditions. Each cap maximizer is either selected or has overlap at
least $1-b$ with a selected direction. Applying the triangle
inequality after optimal rotations, for the distance
$\sqrt{2-2|\ip u v|}$, gives the asserted cover. Finally for
$\mu=\ip c v$ the line sums and \eqref{eq:stationary} give
$\lambda\ov\mu=\mu^{d-1}$. This forces $\mu=0$ when $|\mu|\le1/2$.
\end{proof}

We will need a stronger amplitude bound than the Euclidean norm gives.
Condition on the first letter $i$ under $w/n^d$. The expectation of
the product of the other $d-1$ values of $u$ equals $\lambda\ov u_i$.
Split them into two nonempty groups. Within each group the conditional
law is a product law, since the group together with $i$ is proper.
Cauchy--Schwarz gives $\lambda a_i\le1$. For $\lambda\ge3/4$ this yields
\begin{equation}\label{eq:defect}
 a_i^2\le1+4\tau,\qquad
          \sum_i|a_i^2-1|\le8n\tau ,
\end{equation}
by summing the positive deviations and using $\sum_i a_i^2=n$.

\section{Localization of the Gaussian integral}\label{sec:localization}

A uniform loss on the unit sphere does not by itself give an
adequate bound if one takes absolute values in the integral in
\cref{sec:pairing}. We deform only the conjugate variables. This
allows the polynomial that tests the coefficient to be evaluated
close to the part of $z$ that matters for $F$.

\begin{lemma}\label[lemma]{lem:transport}
Fix $0<\delta<1$. Suppose $n/2\le m=dk+h\le n$ and $P$ is
homogeneous of degree $m$. Let $B\ge0$. Suppose that for each $w_0\in\C^X$
there exists $0\le b\le1$ such that
\begin{equation}\label{eq:cut}
 |P(w_0)|\le B(b\norm{w_0})^m,\qquad
 b^e |G(w_0)|\le((1-\delta)\norm{w_0})^e
                   \quad ((G,e)=(F,d),(L,1)).
\end{equation}
For $n$ sufficiently large in terms of $d,\delta$,
\[
                 |\pair{F^k L^h}{P}|\le B(1-\delta/4)^m .
\]
\end{lemma}

\begin{proof}
\emph{The matrix slice.}
Let $M(y)$ be the $n$ by $N_0=n^{d-2}$ matrix obtained by inserting
$y$ in the first slot of $T$, using the second slot as the row index.
The flattening bounds give $\norm{M(y)}_{\HS}\le\norm y$ and, for
$B_i=M(e_i)$ with $e_i$ the coordinate vectors,
\[
             \sum_i B_i^*B_i\le I_{N_0},\qquad \sum_i B_iB_i^*\le I_n.
\]
Indeed the respective quadratic forms are squared norms of the
other two flattenings after grouping the last $d-2$ indices.
For either $(G,e)$ in \eqref{eq:cut}, if $\norm y,\norm{y'}\le R_0$,
\begin{equation}\label{eq:slice}
 |G(y)-G(y')|\le d\,\norm{M(y-y')}_{\op}\, R_0^{e-1}.
\end{equation}
For $F$, change one argument at a time and use symmetry, with the
remaining tensor product having norm at most $R_0^{d-1}$.
For $L$, use $L(y)=T(y,c,\ldots,c)$.

\emph{The deformation.}
Fix small $s,a>0$ to be specified below. Set
\[
 f(y)=\tfrac14\tr\big((M(y)^*M(y))^2\big),\quad
 x=\arg\min_y\left(\tfrac12\norm{z-y}^2+a f(y)\right),
 \quad p=z-x,\quad w_0=p+s^2z .
\]
For $A=M(y)$ and $B'=M(y')$, the second real derivative of $f$
in direction $y'$ equals
\[
 \tfrac12\norm{A^*B'+(B')^*A}_{\HS}^2+\norm{B'A^*}_{\HS}^2
       \le2\norm{A^*B'}_{\HS}^2+\norm{B'A^*}_{\HS}^2.
\]
It is nonnegative. In the bound above the two sums are
\begin{align*}
 \sum_i\norm{A^*B_i}_{\HS}^2
  &=\tr_n\left(AA^*\sum_i B_iB_i^*\right)\le\norm A_{\HS}^2,\\
 \sum_i\norm{B_i A^*}_{\HS}^2
  &=\tr_{N_0}\left(A^*A\sum_i B_i^*B_i\right)\le\norm A_{\HS}^2 .
\end{align*}
Here the subscript gives the size of the matrix in the trace.
Summing over $e_i,\ii e_i$ gives
$\tr_{\R}\nabla^2 f(y)\le6\norm y^2$.
Strict convexity and coercivity now give the unique minimum.
The equation $x+a\nabla f(x)=z$ makes $x$ smooth, and for
$H=a\nabla^2 f(x)$ we have
\[
 0\le Dp=I-(I+H)^{-1}\le I,\qquad Dp\le H .
\]
Euler's identity gives $\Re\ip x p=4af(x)\ge0$. In particular
\begin{equation}\label{eq:prox}
 \norm x,\norm p\le\norm z,\qquad
 a\norm{M(x)}_{\op}^4\le4af(x)\le\norm z^2,\qquad
 \Re\ip{w_0}z\ge\norm p^2+s^2\norm z^2 .
\end{equation}

In the Gaussian integral replace $\ov z$ in both the conjugate
polynomial and the exponent by $\ov{w_0}$, inserting the complex
Jacobian $\det(\partial_{\ov z}\ov{w_0})$. Here is a justification.
Put $W=(1-t)\ov z+t\ov{w_0}$, $A=\partial_{\ov z}W$, and let $J_j$
be the determinant of $A$ with column $j$ replaced by $\partial_t W$.
For any entire function $U(z,W)$ we have
\[
  \partial_t\big(U(z,W)\det A\big)
       =\sum_j\partial_{\ov z_j}\big(U(z,W)J_j\big).
\]
The derivatives on $U$ agree by $AJ=(\det A)\partial_tW$.
When the determinants are differentiated, terms involving two
different columns cancel in pairs by equality of mixed partials.
Apply this with
$U(z,W)=F(z)^k L(z)^h\ov{P(\ov W)}\exp(-\sum_j z_jW_j)$.
The modulus of the exponential is at most $e^{-s^2\norm z^2}$ for
$0\le t\le1$ by \eqref{eq:prox}, taking $s<1$. All other factors
and the needed derivatives have polynomial growth for fixed $n$.
Indeed a second differentiation of the equation for $x$ uses
$(I+H)^{-1}$ of norm at most one and third derivatives of $f$
linear in $x$. Integration by parts in real coordinates and then
integration in $t$ prove the identity.

Write $J_0$ for multiplication by $\ii$. The complex linear part
$C=(Dp+J_0^{-1}DpJ_0)/2$ is Hermitian positive semidefinite, with
$\tr_{\C}C=\tr_{\R}(Dp)/2\le\tr_{\R}H/2$.
Thus $\partial_{\ov z}\ov{w_0}=s^2I_n+\ov C$.
Applying $1+t\le e^t$ to the eigenvalues after factoring out $s^2$
gives
\begin{equation}\label{eq:det}
 |\det(\partial_{\ov z}\ov{w_0})|
     \le (s^2)^n\exp\big(6a\norm z^2/s^2\big).
\end{equation}

\emph{The cost of transport.}
Take $\rho=\delta/100$, choose $0<\eta<1$ so that
$27e\eta/\rho\le\delta/2$, and set
\[
 s=\eta^d/(2d),\qquad a=\rho s^6/6,\qquad
 R_*=\sqrt m+\norm p+s\norm z.
\]
We have $\norm{w_0}\le R_*$ and $\norm{p-w_0}\le s R_*$.
By \eqref{eq:prox} we have $\norm{M(x)}_{\op}\le s^{d+1}R_*$
for $m$ sufficiently large. Indeed it suffices that
$a s^{4(d+1)+2}m\ge1$. In \eqref{eq:slice} go from $z$ to $p$
with $R_0=\norm z\le R_*/s$, then from $p$ to $w_0$ with $R_0=R_*$.
For both factors this gives
\[
 |G(z)-G(w_0)|\le 2ds R_*^e\le(\eta R_*)^e.
\]
Multiplying by $b^e$, applying \eqref{eq:cut} and the binomial theorem,
then taking the product over all factors, gives
\begin{align*}
 |F(z)^kL(z)^h P(w_0)|
 &\le B\big[((1-\delta)\norm{w_0}+\eta R_*)\norm{w_0}\big]^m\\
 &\le B\big[(1-\delta)\norm p^2+3\eta R_*^2\big]^m .
\end{align*}
The second line uses $\norm{w_0}^2-\norm p^2\le2sR_*^2$.

By \eqref{eq:prox} and~\eqref{eq:det} the Jacobian times the exponential is
bounded by
\[
 (s^2)^n e^{-\norm p^2-\rho s^2\norm z^2}
                   e^{-(1-3\rho)s^2\norm z^2}.
\]
Put $u=\norm p/\sqrt m$, $v=s\norm z/\sqrt m$. Then
\[
 u^2e^{1-u^2-\rho v^2}\le1,\qquad
 (1+u+v)^2e^{1-u^2-\rho v^2}\le9e/\rho .
\]
Thus the first exponential and the polynomial bound together cost
at most $B(m/e)^m(1-\delta/2)^m$. Use $(m/e)^m\le m!$.
The remaining Gaussian with the prefactor $(s^2/\pi)^n$ integrates
to $(1-3\rho)^{-n}$. Since $n\le2m$, we have
$(1-\delta/2)(1-3\rho)^{-2}\le1-\delta/4$, proving the lemma.
\end{proof}

\subsection{Projection to low orthogonal degrees}
Fix $0<\alpha\le1/100$ and put $l=\lfloor\alpha n\rfloor$.
For a unit vector $v$ and a polynomial $P$, write
$z=y+x$ with $y=v\ip v z$ and $x\perp v$.
Let $\Pi_v P$ keep the terms of degree at most $l$ in $t$ in
$P(y+tx)$, evaluated at $t=1$. Distinct such degrees are orthogonal
for the pairing, by rotating $v^\perp$ and using unitary invariance.
In particular $\pair{G}{\Pi_v P}=\pair{\Pi_v G}{P}$.

\begin{lemma}\label[lemma]{lem:sectors}
Choose $b\le\alpha/256$ and $\cV$ as in \cref{lem:cover}, with fixed
$b,\xi,\eps$. There is $\kappa>0$ such that, uniformly for $r\le R$,
\begin{equation}\label{eq:sectors}
 \pair{F^kL^h}{Q_D}
     =\sum_{v\in\cV}\pair{\Pi_v(F^kL^h)}{Q_D}
                      +O(e^{-\kappa n}).
\end{equation}
\end{lemma}

\begin{proof}
From $t\le e^{t-1}$ for $t\ge0$,
\[
 |Q_D(z)|\le e^{R/2}\exp\big(n(\norm z^2-1)/2\big).
\]
On the unit sphere Cauchy's coefficient bound on $|t|=1$ gives
$|\Pi_v Q_D|\le(n+1)e^{R/2}$. If $\norm x^2\le\alpha/8$, use
$|t|=e$ instead. The extra cost is at most $\exp(4n\norm x^2)$
and the discarded degrees cost at most $\exp(-\alpha n)$.
Hence
\[
 |Q_D-\Pi_vQ_D|\le(n+1)e^{R/2}e^{-\alpha n/2}.
\]
If $\norm y^2\le\alpha/8$, dilate $y$ instead. The degrees kept
in $y$ are at least $m-l\ge\alpha n$, giving the same bound for
$|\Pi_vQ_D|$.

Put $P=Q_D-\sum_{v\in\cV}\Pi_v Q_D$. It is bounded on the sphere
by $B=(1+2n(n+1))e^{R/2}$. If $1-|\ip v z|\le4b$ for a selected
$v$, then $\norm x^2\le8b$ and for every other $v'$,
$|\ip{v'}z|^2\le2(b^2+8b)\le\alpha/8$. Thus $|P|\le B e^{-\alpha n/2}$
there. Outside all these caps $|F|\le1-\eps$ and $|L|\le1-4b$
since $c$ is selected. Take $0<\delta\le\min(\eps/d,b,\alpha/4)$.
The requirements of \cref{lem:transport} hold by homogeneity, using
$1-\delta$ as the multiplier in \eqref{eq:cut} inside the caps and
$1$ elsewhere. Apply the lemma and transfer each projection to the
first argument. This proves \eqref{eq:sectors} without any simultaneous
orthogonality assumption on different projections.
\end{proof}

\section{Expansion about one direction}\label{sec:rows}

Fix $v$ in \cref{lem:cover}. In this and the next two sections
constants may depend on $d,R$. Set
\[
 A=A(z)=\ip v z,\qquad W_i=W_i(z)=\sqrt n\,z_i-u_i A .
\]
Thus $\sum_i\ov u_iW_i=0$. Expanding $F$ at $z=vA+W/\sqrt n$
gives a term $\lambda A^d$, no term linear in $W$ by stationarity,
and a term for each set $s\subseteq[d]$ of at least two active
positions. For $|s|\ge3$ this term is
\begin{equation}\label{eq:mask}
       A^{d-|s|}\sum_{x\in X^d}\frac{w(x)}{n^d}
          \prod_{j\notin s}u(x_j)\prod_{j\in s}W_{x_j}.
\end{equation}

\subsection{The two active positions}
By symmetry it suffices to activate the first two positions.
Write
\[
 M_{ij}=n^{-d/2}\sum_{y\in X^{d-2}}w(i,j,y)\prod_{\nu=1}^{d-2}v(y_\nu),
 \qquad B_{ij}=M_{ij}-\lambda\ov v_i\ov v_j .
\]
Then the term is
\begin{equation}\label{eq:twoactive}
             A^{d-2}\sum_{i,j}\frac{B_{ij}}{n} W_iW_j.
\end{equation}
The subtraction leaves the polynomial unchanged. The flattening
with two slots on one side gives $\sum|M_{ij}|^2\le1$ and
$\sum M_{ij}v_iv_j=\lambda$. Consequently
\begin{equation}\label{eq:matrix}
 \sum_{i,j}|B_{ij}|^2\le2\tau,\qquad
 \frac1n\sum_{i,j}|B_{ij}|\le\sqrt{2\tau},\qquad
 n|B_{ij}|\le 2^{d-2}+4 .
\end{equation}
The last bound uses $\sum_y w(i,j,y)=n^{d-2}$ and $a_i\le2$.
For $v=c$, $B$ vanishes. Otherwise $\sum_i v_i=0$, so
$M_{ii}=0$ since $w(i,i,y)=1$. Collecting the diagonal parts of all
$C_d$ pairs in \eqref{eq:twoactive} gives exactly
\begin{equation}\label{eq:diag}
 A^{d-2}\frac{C_d\lambda}{n}\cD,\qquad
                      \cD=-\frac1n\sum_i\ov u_i^{\,2} W_i^2.
\end{equation}
This particular term will survive at two free points.

\subsection{Organizing the powers}
At $v=c$ all $h$ copies of $L$ equal $A$, and we put $p=0$.
At every other $v$, $L=n^{-1}\sum_iW_i$ and we put $p=h$.
Choose $j$ of the $k$ copies of $F$ in which to use terms other than
$\lambda A^d$. We obtain the factor
$\binom kj\lambda^{k-j}$ and a list of $N=j+p$ rows. A row is a
choice of active positions and a weight on the letters in these
positions. The first $j$ rows come from \eqref{eq:mask}, an
off-diagonal pair in \eqref{eq:twoactive}, or \eqref{eq:diag}.
Each of the other $p$ rows consists of one uniform letter. At $c$
we omit the zero pair rows. There are at most $(2^d+1)^j$ lists
of row types.

For a fixed list let $\ell$ be the sum of the numbers of active
positions. Their letters, in order, form a word $(x_1,\ldots,x_\ell)$.
By the projection in \cref{lem:sectors} we keep precisely the lists
with $\ell\le l$, and pair
\[
                  A^{m-\ell}\prod_{\nu=1}^\ell W_{x_\nu}
\]
with $Q_D$, summing over the words with their row weights.
If $N=0$ this gives $\pair{L^m}{Q_D}=1$ at $c$.

\begin{lemma}\label[lemma]{lem:single}
For $N\ge1$ put $\beta=\sqrt{(d+R)N/n}$. If $\ell\le l$ and
$\beta\le1$, then
\begin{equation}\label{eq:single}
 \left|\pair{A^{m-\ell}\prod_{\nu=1}^\ell W_{x_\nu}}{Q_D}\right|
 \le C^N\prod_{i\,\mathrm{single}}
       \big(\beta+|a_i^2-1|+\ind_{\{i\in D\}}\big),
\end{equation}
where a letter is single if it occurs exactly once in the word.
\end{lemma}

\begin{proof}
Write $b_i$ for the multiplicities. In expanding the $W$'s,
the factors $\sqrt n z_i$ retained must have distinct indices outside
$D$. For any such set $S$, the pairing of the corresponding monomial
times $A^{m-|S|}$ is
\[
          \frac{n^{|S|}}{(m)_{|S|}}\prod_{i\notin D\cup S}\ov u_i .
\]
This follows by taking the squarefree coefficient in the remaining
power of $A$. Let $Y$ have density $y^m e^{-y}/m!$ on $y>0$ and
$V=n/Y$, so that $\E V^b=n^b/(m)_b$ for $0\le b\le m$.
Up to the common factor $\prod_i\phi_i^{b_i}\prod_{i\notin D}\ov\phi_i$,
the pairing in \eqref{eq:single} is
\begin{equation}\label{eq:gamma}
 \prod_{\substack{i\notin D\\ b_i=0}}a_i
 \prod_{i\in D}(-a_i)^{b_i}
 \ \E\prod_{\substack{i\notin D\\ b_i>0}}
       (-1)^{b_i}a_i^{b_i-1}(a_i^2-b_iV).
\end{equation}
Indeed, for each present letter outside $D$ one either retains no
coordinate or chooses one of its $b_i$ occurrences. No division by an
amplitude is involved.

For $1\le\ell\le l$, $\norm{V-1}_{L^\ell}=O_R(\sqrt{\ell/n})$.
To see this, $\norm{1/Y}_{L^{2\ell}}=((m)_{2\ell})^{-1/(2\ell)}
=O(1/n)$. For $|t|\le1/2$,
$\E e^{t(Y-m-1)}\le e^{(m+1)t^2}$ by the density.
Taking $t=\pm\sqrt{\ell/n}$ and using
$x^{2\ell}\le(2\ell/(e|t|))^{2\ell}e^{|t|x}$ for $x\ge0$
gives $\norm{n-Y}_{L^{2\ell}}=O_R(\sqrt{n\ell})$.
H\"older's inequality proves the claim.

The absent amplitudes have product at most $e^{(r+\ell)/2}$ by
$a_i\le e^{(a_i^2-1)/2}$ and $\sum a_i^2=n$. Apply H\"older with
exponent $\ell$ to the at most $\ell$ random factors. Each repeated
letter costs at most a constant to the power $b_i$, since $a_i\le2$.
A single outside $D$ costs at most $|a_i^2-1|+O_R(\beta)$, and
a single inside $D$ costs at most two. This gives \eqref{eq:single}.
\end{proof}

\section{Summing the words}\label{sec:words}

We give the summation argument in detail. It must handle both many
rows, when a geometric bound suffices, and a bounded number of rows,
when a gain tending to infinity is needed. A diagonal pair has no
single letter even when it meets no other row. This is the one row
type for which the second gain will be unavailable.

\subsection{An estimate for a fixed list}
Let $t_i$ be the length of row $i$ and $\mu_i$ its absolute weight,
summing absolute values over any inactive positions. For $t_i<d$
we have $\mu_i(x)\le C n^{-t_i}$ by \eqref{eq:mask} and~\eqref{eq:matrix} and
the proper marginals. At $t_i=d$ the measure is $w/n^d$. For a
pair its total mass is at most $C_d\sqrt{2\tau}$, including the
multiplicity in \eqref{eq:diag}. The product $\prod_i\mu_i$ is a
measure on the words. All integrals in this section are finite sums.

\begin{lemma}\label[lemma]{lem:exposure}
Suppose $N\ge1$, $H\ge1$ and
\begin{equation}\label{eq:exposure}
 H^6\beta\le1,\qquad dN\le n\beta^2,\qquad
 H^6\int d\mu_i\le1\quad(t_i=2).
\end{equation}
Let $0\le D_x'\le3$ with $H^6\sum_xD_x'\le n\beta$.
Choose $1\le g_i\le H$, taking $g_i=1$ for a single-position
row and $g_i^6\le N$ for a diagonal pair.
Then with $C$ independent of $H$,
\begin{equation}\label{eq:gain}
 \left(\prod_i g_i\right)
 \int\prod_{x\,\mathrm{single}}(\beta+D_x')\,\prod_i d\mu_i
                 \le C^N \beta^{2j+p}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Conditional estimates.}
Reveal the rows in any order. If $E$ is the set of letters already
seen, put
\[
 P_x=1+\beta^{-1}H^6D_x'+\beta^{-2}\ind_{\{x\in E\}}.
\]
We have $\sum_x P_x\le3n$ by $|E|\le dN$. Let $A_i$ be the set
of letters of the current row and $q_i=t_i-|A_i|$.
Set $T_i=A_i$ except for a row of $d$ distinct letters, where we
remove its first letter. Define
\[
 Q_i=\beta^{-2q_i}\prod_{x\in T_i}P_x
       \big(1+(g_i^6-1)\ind_{\{t_i=2,\ q_i=1\}}\big)
                     +H^6\ind_{\{t_i=2\}} .
\]
For every history, $\int Q_i\,d\mu_i\le C$. The last summand costs
at most one. For the product term, each repetition within the row
can be charged $N\beta^{-2}$, since this covers even the extra
factor $g_i^6$ on a diagonal pair. Under independent uniform draws
each successive position costs on average at most
$3+dN\beta^{-2}/n\le4$, charging $P_x$ for the first occurrence
of $x$. This bounds the integral for $t_i<d$. For a full row with
a repetition we again have the product weights. On a full row with
no repetitions, drop the distinctness restriction after writing the
product over the last $d-1$ positions. Their law is a product law.
This proves the conditional estimate.

\emph{Averaging the orders.}
Fix the word in the support of the product measure. Randomize the order
of the rows uniformly. Let $B_i$ consist of letters in $T_i$ that are
single in the whole word. Write
\[
 s_i=2q_i+2|T_i\cap E|+|B_i|,\qquad
 e_i=\ind_{\{t_i=2,\ q_i=1\ \mathrm{or}\ t_i=2,\ A_i\cap E=\varnothing\}} .
\]
Then
\begin{equation}\label{eq:score}
       Q_i\ge\beta^{-s_i}g_i^{6e_i}\prod_{x\in B_i}(\beta+D'_x).
\end{equation}
Indeed, previously seen letters supply $\beta^{-2}$ each and are
disjoint from $B_i$. The only extra check is for a distinct pair
disjoint from $E$. Use
$R_0\prod(1+y_x)\le R_0+\prod(1+R_0y_x)$ for $R_0\ge1$, $y_x\ge0$,
with $R_0=g_i^6$ and $y_x=D'_x/\beta$ on $B_i$.
The additive $H^6$ in $Q_i$ covers $R_0$.

Every letter occurring in another row lies in $E$ with probability
at least $1/2$. Among letters in $T_i$ occurring in no other row,
at most $q_i$ fail to be single. Hence
$\E s_i\ge q_i+|T_i|$. This is at least three when $t_i\ge3$,
since the only deletion is at $t_i=d\ge4$. For these rows we can
use the excess over two to gain $g_i$, by $H^6\beta\le1$.
For a diagonal pair $s_i\ge2$ and $e_i=1$. For a distinct pair
$\E s_i\ge2$. If a letter occurs in at least three different rows,
its probability of having appeared is at least $2/3$, giving an
excess of at least $1/3$ in $\E s_i$. Otherwise our pair meets at
most two other rows and appears before all of them with probability
at least $1/3$. In either case
\[
       \beta^{-\E s_i}g_i^{6\E e_i}
              \ge \beta^{-\min(t_i,2)}g_i.
\]
The same inequality holds for the single-position rows.

Each single letter omitted from $T_i$ has weight at most four.
Multiply \eqref{eq:score} and use convexity of the exponential to
average the right side over the orders. It follows that
\[
 \prod_{x\,\mathrm{single}}(\beta+D'_x)\prod_i g_i
   \le 4^N\beta^{2j+p}\,\E_{\rm order}\prod_i Q_i .
\]
For each order integrate in reverse order using the conditional
estimate. This proves \eqref{eq:gain}.
\end{proof}

\subsection{Uniform bounds by order}
Let $S_j(v)$ denote the full contribution with $j$ chosen copies
of $F$, including $\binom kj\lambda^{k-j}$ and all allowed lists.
Set it equal to zero when $j>k$ or no list is kept.
The estimates below also apply to any subcollection of the lists,
with absolute values taken after pairing each word.

For $N=j+p>0$ assume
\begin{equation}\label{eq:budget}
        128dH^6\beta\le1,\qquad H^6 C_d\sqrt{2\tau}\le1 .
\end{equation}
Set $D_x^*=|a_x^2-1|+\ind_{\{x\in D\}}$ and
\[
 q_*=\frac{H^6(8n\tau+R)}{n\beta},\qquad D'_x=\frac{D_x^*}{2+q_*}.
\]
By \eqref{eq:defect} these numbers meet the conditions of
\cref{lem:exposure}. Replacing $D^*$ by $D'$ in \eqref{eq:single}
costs at most
\[
   (2+q_*)^{dN}\le2^{dN}\exp\big(H^6\beta(8n\tau+R)\big),
\]
since $dN\le n\beta^2$. Away from $c$, a kept list satisfies
$j+h\le l$, so $d(k-j)=n-r-h-dj\ge n/2$ if $\alpha$ is small
enough in terms of $d$ and $n$ sufficiently large. Thus
$\lambda^{k-j}\le e^{-n\tau/(2d)}$. At $c$ the same inequality
is an equality. By \eqref{eq:budget} the two exponentials together
are at most $e^R e^{-n\tau/(8d)}$.

Finally
$\binom kj\beta^{2j}\le(d+R)^j N^j/j!\le(d+R)^j e^N$.
Combining \cref{lem:single,lem:exposure}, including the number of row
types, gives for some $C$ depending only on $d,R$
\begin{equation}\label{eq:boundorder}
   |S_j(v)|\le C^{j+p}\beta^p e^{-n\tau/(8d)}/G ,
\end{equation}
where $G$ is any common lower bound for $\prod_i g_i$ on the lists
being summed. For $p\ge2$ the corresponding bound for $n|S_j(v)|$ is
\begin{equation}\label{eq:scaledorder}
    C^{j+2}(d+R)(j+p)(C\beta)^{p-2} e^{-n\tau/(8d)}/G .
\end{equation}

Fix $H_0\ge4C$, then take $\alpha>0$ and $\tau_0>0$ sufficiently
small that \eqref{eq:budget} holds with $H=H_0$ and $C\beta\le1/2$
for $N\le\alpha n$, $\tau\le\tau_0$. This fixes the projection for
the rest of the proof. If $N\ge H_0^6$ use $g_i=H_0$ on each of
the $j$ rows from $F$, hence $G=H_0^j$. For $N<H_0^6$ take all
$g_i=1$. Enlarging a constant to cover the bounded range, we obtain
\begin{equation}\label{eq:tail}
  |S_j(c)|\le C' 2^{-j},\qquad
 n|S_j(v)|\le C' 2^{-j} e^{-n\tau/(8d)}
\end{equation}
with the second bound for $v\ne c$ and $p\ge2$. Indeed $(j+p)2^{-(p-2)}=O(j+1)$ for $p\ge2$.
The case $N=0$ was computed directly.

We record the consequences at fixed $j$, uniformly for $n\tau\le K$
with $K$ fixed.
For $p\ge3$ the bound \eqref{eq:scaledorder} tends to zero, uniformly
also in $p$. First discard large $p$ using $C\beta\le1/2$, then
use $\beta\to0$ for bounded $p$. At $c$ and $j>0$, or at $p=2$
on the lists containing a row from $F$ other than a diagonal pair,
we may take $G=H$ for any fixed $H$ and all sufficiently large $n$.
Indeed $N$ is bounded, \eqref{eq:budget} eventually holds, and one
such row can be assigned $g_i=H$ with all others assigned one.
Sending $H$ to infinity proves convergence to zero in
\eqref{eq:boundorder} at $c$ and in \eqref{eq:scaledorder} for those
lists at $p=2$. This leaves just the lists made entirely of diagonal
pairs and two single-position rows.

\section{The diagonal contribution}\label{sec:diagonal}

Here $h=2$, $D=\varnothing$, $m=n$ and $v\ne c$. We evaluate the
remaining list at fixed order before summing.

\begin{lemma}\label[lemma]{lem:diag}
For fixed $j,K$ and $n\tau\le K$,
\begin{equation}\label{eq:fixeddiag}
        [A^{n-2j-2}L^2\cD^j,Q_\varnothing]_n
                     =-ZU/n+O_{j,K}(n^{-2}).
\end{equation}
\end{lemma}

\begin{proof}
Put $t_i=z_i/\sqrt n$, so that $A=\sum_i\ov u_i t_i$,
$L=\sum_i t_i$ and $W_i=nt_i-u_iA$. Define
\[
  \gamma=\frac1n\sum_i a_i^4,\qquad
  b_i=\ov u_i\big(2(a_i^2-1)-(\gamma-1)\big),\qquad
  J=A+\sum_i b_i t_i.
\]
By \eqref{eq:defect}, $\sum_i|1-a_i|\le8K$, $n|\gamma-1|=O(K)$
and $\sum_i|b_i|=O(K)$. Expanding \eqref{eq:diag} gives
\[
           \cD=AJ-n\sum_i\ov u_i^{\,2}t_i^2.
\]
Terms divisible by a square never contribute to the test. The pairing
on the left of \eqref{eq:fixeddiag} therefore equals
$[A^{n-j-2}L^2 J^j,Q_\varnothing]_n$.

For $S\subseteq X$ write $Z(S)=\prod_{i\in S}\ov u_i$ and
$P(S)=\sum_{i\in S}\phi_i$. If $|X\setminus S|\le j+2$, then
\[
       |Z(S)|\le e^{8K},\qquad |P(S)|\le8K+j+2 ,
\]
using $\sum_i u_i=0$. The identity
\[
 Z(S\setminus\{x\})
   =\phi_x Z(S)+(1-a_x) Z(S\setminus\{x\})\qquad(x\in S)
\]
first gives $\sum_{x\in S}Z(S\setminus\{x\})=O_{j,K}(1)$
when $|X\setminus S|\le j+1$. For $|X\setminus S|\le j$, apply
it twice in the ordered sum over $x\ne y$ to obtain
\begin{align}
 \sum_{\substack{x,y\in S\\x\ne y}}Z(S\setminus\{x,y\})
 &=Z(S)\left(P(S)^2-\sum_{x\in S}\phi_x^2\right)+O_{j,K}(1)
 \notag\\
 &=-nU Z(S)+O_{j,K}(1).\label{eq:twodraws}
\end{align}
Indeed, writing $d_x=1-a_x$, the error is the sum of
$2\sum_x d_xZ(S\setminus\{x\})P(S\setminus\{x\})$ and
$\sum_{x\ne y}d_xd_y Z(S\setminus\{x,y\})$ over $S$. Both are
bounded by the preceding estimates. This argument also covers zeros
among the $u_i$.

Expand $J^j$ by choosing $b$ exceptional factors $\sum_i b_i t_i$.
For any one choice the pairing is
\[
 \frac1{(n)_{b+2}}\sum_{\substack{i_1,\ldots,i_b\\\text{distinct}}}
 b_{i_1}\cdots b_{i_b}
 \sum_{\substack{x,y\in S\\x\ne y}}Z(S\setminus\{x,y\}),
        \qquad S=X\setminus\{i_1,\ldots,i_b\}.
\]
This follows by reading the $b+2$ specified letters and placing the
remaining power of $A$ in all orders. By \eqref{eq:twodraws} and
$\sum_i|b_i|=O(K)$, each choice with $b\ge1$ contributes
$O_{j,K}(n^{-2})$. The choice $b=0$ gives $-ZU/n+O_{j,K}(n^{-2})$.
\end{proof}

\begin{proof}[Proof of \cref{prop:formula}]
Fix the $\alpha,\tau_0$ of \cref{sec:words} and choose
$\eps\le\tau_0$ in \cref{lem:cover}. We claim that uniformly in
the selected directions,
\begin{equation}\label{eq:each}
 \pair{\Pi_v(F^kL^h)}{Q_D}=
 \begin{cases}
 1+o(1)&v=c,\\
 o(1/n)&v\ne c,\ h\ge3,\\
 -(\lambda(1+C_d/n))^k ZU/n+o(1/n)&v\ne c,\ h=2,\ D=\varnothing .
 \end{cases}
\end{equation}
At $c$ the order zero term is one. At two free points and away from
$c$, the list of $j$ diagonal pairs, when $2j+2\le l$, contributes
\[
 \binom kj\lambda^k(C_d/n)^j
             [A^{n-2j-2}L^2\cD^j,Q_\varnothing]_n.
\]
After scaling by $n$, compare this to
$-\binom kj\lambda^k(C_d/n)^j ZU$ at each order, even beyond the
cutoff where the original term vanishes. The comparison terms are
bounded by $C_d^j e^{-n\tau/(8d)}/j!$ since $k=(n-2)/d$.
Together with \eqref{eq:tail} this allows us first to discard
large $j$, then large $n\tau$, at arbitrarily small total cost in
the scaled error. For bounded $j,n\tau$ the comparison follows from
\cref{lem:diag} since $2j+2\le l$ eventually. All other terms tend
to zero on their respective scales by the end of \cref{sec:words}.
The binomial theorem gives \eqref{eq:each}.

For each fixed $b\le\alpha/256$ and $\xi>0$ small enough,
\cref{lem:sectors} now gives \eqref{eq:formula} with a uniform
$o(1)$ error, by summing at most $(1+\xi)n$ terms. To ensure the
two vanishing bounds in the proposition, take $b,\xi$ tending to
zero in steps. At step $s$ choose $\eps$ as above for these fixed
parameters, then an increasing threshold on $n$ beyond which the
total error is at most $1/s$. Use that family up to the next threshold.
\end{proof}

\section{Two free points}\label{sec:signs}

We prove \cref{thm:two}. Throughout this section $n=dk+2$ and
$D=\varnothing$. Write $\E$ for uniform averaging on $X$ and
$\E_q$ for averaging over ordered blocks.

\subsection{The largest possible contribution}
For every $v\in\cV\setminus\{c\}$ we have
\begin{equation}\label{eq:repeats}
        \lambda=c_n\E_q\prod_{\ell=1}^d u(x_\ell)+O_d(n^{-2}),
          \qquad \lambda\le c_n+O_d(n^{-2}).
\end{equation}
Indeed, for independent uniform draws the product of the $u$'s
has expectation zero on imposing any one equality of two positions,
by the zero mean of a remaining letter. The intersection of any two
different equalities has probability $n^{-2}$. As $a_i\le2$, the
total contribution of repeated tuples is $O_d(n^{-2})$.

For the inequality, split the positions into two nonempty groups
and apply Cauchy--Schwarz. Within each group the mean of the product
of the $a_i^2$ under sampling without replacement is at most
$(\E a^2)^{\text{group size}}=1$. This elementary symmetric mean
inequality follows by taking a maximizer at fixed sum with minimum
sum of squares. Replacing two unequal entries by their average can
only increase the elementary symmetric polynomial, and strictly
decreases the sum of squares. This proves $\E_q\prod_\ell a(x_\ell)\le1$.

By \eqref{eq:mass} and~\eqref{eq:repeats},
\[
            \big(\lambda(1+C_d/n)\big)^k\le1+O_d(1/n).
\]
Since $|ZU|\le1$, \cref{prop:formula} proves the upper bound.
For the lower bound suppose it fails. Then we can choose a sequence
of systems with $n\to\infty$ and $M(\varnothing,k)/\cL(0,k)\to0$.
Taking real parts in \eqref{eq:formula}, the sum of the real parts
of the terms inside the sum is $n+o(n)$. Each is at most
$1+O_d(1/n)$ and there are at most $(1+o(1))n$ terms. Discarding
$o(n)$ of them, we obtain $J=(1+o(1))n$ directions for which
\begin{equation}\label{eq:tight}
          |Z|=1-o(1),\qquad |U|=1-o(1),\qquad
                   \lambda=c_n+o(1/n)
\end{equation}
uniformly. In detail, the sum of the nonnegative deficits from the
common upper bound is $o(n)$. Discard deficits larger than the square
root of their mean, retaining all terms when the mean is zero.
All three moduli tend uniformly to one, and taking a $k$th root
in the real power gives the last relation.

Since $\sum_i a_i^2=n$,
\[
           \sum_i(a_i-1)^2=2\sum_i(1-a_i)\le-2\log|Z|=o(1).
\]
Thus every amplitude tends uniformly to one. Moreover
\[
 0\le \E_q\left[\prod_\ell a(x_\ell)
                    \left(1-\Re\prod_\ell\phi(x_\ell)\right)\right]
       \le 1-\lambda/c_n+O_d(n^{-2})=o(1/n).
\]
We can remove the weights. Indexing the phase functions by the
retained directions, we conclude that, uniformly for $i\ne j$,
\begin{gather}
 \E\phi_i=o(1),\qquad \E\ov{\phi_i}\phi_j=o(1),\qquad
        |\E\phi_i^2|=1-o(1),\label{eq:phases}\\
              \E_q\left|\prod_{\ell=1}^d\phi_i(x_\ell)-1\right|^2
                         =o(1/n).\label{eq:phaseblock}
\end{gather}
The first two relations follow from centering and the overlaps in
\cref{prop:formula}. We show that this family cannot exist.

\subsection{Rounding the phases}
Fix one of the phases $\phi$. Put $w_1=\phi^2$, $\mu=\E w_1$,
$f=w_1-\mu$ and $V=\E |f|^2=1-|\mu|^2=o(1)$.
By $|z^2-1|\le2|z-1|$ on the unit circle,
\[
          1-o(1/n)\le\Re\E_q\prod_{\ell=1}^d w_1(x_\ell).
\]
Expand in $\mu+f$. The linear terms vanish and a pair of centered
factors has mean $-\E f^2/(n-1)$ by sampling without replacement.
Any term with at least three centered factors is bounded in modulus
after averaging by $2^{d-3}\sqrt{n/(n-1)}\,V^{3/2}$. Indeed bound
all factors after the first three by two, then apply Cauchy--Schwarz
to the first two together and the third, using
$\E_q|f(x_1)f(x_2)|^2\le nV^2/(n-1)$. It follows that
\[
 1-o(1/n)\le|\mu|^d+O_d(V/n+V^{3/2})
              \le1-V+O_d(V/n+V^{3/2}).
\]
Since $V=o(1)$, this implies $V=o(1/n)$.

Choose $b$ with $b^2=\mu/|\mu|$. For each $x$ choose a sign
$\sigma(x)$ minimizing $|\phi(x)-b\sigma(x)|$. The other distance
is at least $\sqrt2$, and the product of the distances is
$|w_1(x)-b^2|$. Consequently
\[
        \E|\phi-b\sigma|^2\le1-|\mu|\le V=o(1/n).
\]
By telescoping the product on a block, using the single-position
marginals and \eqref{eq:phaseblock}, we get
$\E_q|b^d\prod_\ell\sigma(x_\ell)-1|^2=o(1/n)$.
Choose the sign $t$ nearest to $\ov b^{\,d}$. A product different
from $t$ costs at least two in squared distance. Thus each retained
direction gives a sign function and a sign $t_i$ such that
\begin{equation}\label{eq:signblock}
          \Prob_q\left(\prod_{\ell=1}^d\sigma_i(x_\ell)\ne t_i\right)
                       =o(1/n).
\end{equation}

\subsection{Exact balance}
Take $\sigma=\sigma_i$ or $\sigma_i\sigma_j$ for $i\ne j$.
Its mean $m_1$ is $o(1)$ by \eqref{eq:phases} and the rounding bound,
conjugating the first factor in the second case. The conclusion
of \eqref{eq:signblock} holds with $t=t_i$ or $t_it_j$ by a union
bound. Write $H_r=\E_q\prod_{\ell=1}^r\sigma(x_\ell)$ for
$0\le r\le d-1$. Then $H_0=1$, $H_1=m_1$ and
\begin{equation}\label{eq:rec}
 (n-r)H_{r+1}=nm_1 H_r-rH_{r-1}\qquad(1\le r\le d-2).
\end{equation}
Indeed, given the first $r$ letters, the next is uniform on the
remaining points. Multiply its conditional mean by the first $r$
signs and use $\sigma^2=1$.

It follows that $H_r=o(1)$ for $1\le r\le d-1$.
But $|H_{d-1}-tm_1|=o(1/n)$ by \eqref{eq:signblock}.
Equation~\eqref{eq:rec} at $r=d-2$ now gives
\[
             |m_1|\le o(1)|m_1|+o(1/n),
\]
since $d-3\ge1$. Thus $nm_1=o(1)$, uniformly in the indices.
This is an integer, hence zero for every index for all sufficiently
large $n$. All the functions $\sigma_i$ are exactly balanced and
pairwise orthogonal.

If $d=4$, take two of them. The number of points where both are
positive is $\frac14\sum_x(1+\sigma_i(x))(1+\sigma_j(x))=n/4$.
This contradicts $n=4k+2$.

\subsection{Complementary parts of a block}
Suppose $d\ge5$ and put $r_0=d-2\ge3$. Define
\[
 S(x_1,\ldots,x_{r_0})=\sum_{i=1}^J t_i\prod_{\ell=1}^{r_0}\sigma_i(x_\ell),
 \qquad T_2(y,z)=\sum_{i=1}^J\sigma_i(y)\sigma_i(z).
\]
On independent uniform draws the second moment of $S$ is $J$,
even with all but one draw fixed, by orthogonality. Conditional on
a specified pair of equal draws, there is still a free independent
draw, so the second moment is again $J$. By a union bound, the
contribution to the second moment from tuples with no repeated letter
is at least $(1-\binom{r_0}2/n)J$. Conditioning on distinctness
only increases this lower bound, giving
\[
                 \E_q S^2\ge(1-\tbinom{r_0}2/n)J.
\]
Use the last two positions of the block for $T_2$. Its second
moment on independent draws is $J$ and $T_2(y,y)=J$. Hence
\[
                \E_q T_2^2=\frac{nJ-J^2}{n-1}=o(n).
\]
On a block, the $i$th summands of $S$ and $T_2$ agree except when the
event in \eqref{eq:signblock} occurs. Cauchy--Schwarz gives
\[
 \E_q(S-T_2)^2\le4J\sum_{i=1}^J
         \Prob_q\left(\prod_{\ell=1}^d\sigma_i(x_\ell)\ne t_i\right)=o(n).
\]
This contradicts $S^2\le2T_2^2+2(S-T_2)^2$, since $J\sim n$.
The contradiction proves the positive uniform lower bound and
completes the proof of \cref{thm:two}. \qed

\section*{Formal verification}

The accompanying Lean 4.36.0 development, with Mathlib 4.36.0,
proves \cref{thm:three,thm:two} and \cref{cor:size} as
\texttt{SteinerMatchings.three\_free}, \texttt{two\_free}
and \texttt{large\_matching}. Points are labelled by
$\{0,\ldots,n-1\}$. A system is a finite set of $d$-subsets
satisfying the unique completion property. Matchings are counted as
unordered subfamilies. The error in \cref{thm:three} is quantified
by an arbitrary positive tolerance, with the order threshold chosen
before the system, the forbidden set and the matching size. In
\cref{thm:two} the positive lower constant is chosen before the
tolerance in the upper bound.

The proofs include the coefficient identity, the contour argument,
the estimates after projection and the sign argument. They reuse
parts of the accompanying \texttt{NearTransversals} library from
\cite{Vine}. To bound the words in \cref{lem:single}, the code first inserts
the forbidden letters to reduce to the full test, and uses a finite
moment functional defined by falling factorials. Formula~\eqref{eq:gamma}
works directly on the reduced test with an inverse gamma variable. The code
also reads the exceptional letters in \cref{lem:diag} recursively.
The formal claims concern the three results above. They assume a
system is given and do not include the results on existence of designs, the literature comparisons or an explicit value of the
lower constant.

\section*{Use of artificial intelligence}
The author directed the project and selected the questions and results.
Astra 6.3, used through Codex, developed the original mathematical
arguments. Astra 6.3 also developed the final proofs, wrote the Lean
formalization and the manuscript, and checked references. Separate sessions
of the same model were used for mathematical review and for the audit of the
formal statements. Claude Opus 5.6 (Anthropic) was used for a further
literature search, a last check of the formal statements and small edits of
the text.
No human expert has reviewed the proofs.


\begin{thebibliography}{99}

\bibitem{AKS}
N. Alon, J.-H. Kim and J. Spencer,
\emph{Nearly perfect matchings in regular simple hypergraphs},
Israel J. Math. \textbf{100} (1997), 171--187.
\doi{10.1007/BF02773639}.

\bibitem{Brouwer}
A. E. Brouwer,
\emph{On the size of a maximum transversal in a Steiner triple system},
Canad. J. Math. \textbf{33} (1981), 1202--1204.
\doi{10.4153/CJM-1981-090-7}.

\bibitem{Gion}
M. Gionfriddo, \emph{Partial parallel classes in Steiner systems},
Colloq. Math. \textbf{57} (1989), 221--227.
\doi{10.4064/cm-57-2-221-227}.

\bibitem{GK}
S. Gould and T. Kelly,
\emph{Advancing the R\"odl nibble: New bounds on matchings and the
list chromatic index of hypergraphs}, \arxiv{2511.11375v1}, 2025.

\bibitem{Hanani}
H. Hanani, \emph{On quadruple systems},
Canad. J. Math. \textbf{12} (1960), 145--157.
\doi{10.4153/CJM-1960-013-3}.

\bibitem{HZ}
J. Hou and Y. Zhang,
\emph{Resolutions of random designs and regular hypergraphs},
\arxiv{2612.35504v1}, 2026.

\bibitem{KKMO}
D. Y. Kang, D. K\"uhn, A. Methuku and D. Osthus,
\emph{New bounds on the size of nearly perfect matchings in almost
regular hypergraphs}, J. Lond. Math. Soc. \textbf{108} (2023),
1701--1746. \doi{10.1112/jlms.12792}. See also \arxiv{2010.04183v2}.

\bibitem{Keevash}
P. Keevash, \emph{The existence of designs},
\arxiv{1401.3665v4}, 2024.

\bibitem{Kelly}
T. Kelly, \emph{Nibble methods in graph theory},
\href{https://tomkelly.math.gatech.edu/notes/nibble-chapter-expanded.pdf}{expanded chapter},
Conjecture~A, p.~25.

\bibitem{Mont}
R. Montgomery, \emph{A proof of the Ryser--Brualdi--Stein conjecture
for large even $n$}, \arxiv{2310.19779v1}, 2023.

\bibitem{TZ}
Y. Tang and Y. Zhao,
\emph{Counting near-spanning matchings in Latin squares and Steiner triple systems},
\arxiv{2609.11006v2}, 2026.

\bibitem{Vine}
E. Vine,
\emph{Counting partial transversals in Latin squares and matchings in Steiner triple systems},
Zenodo, 2026. \doi{10.5281/zenodo.25770847}.

\bibitem{Vu}
V. H. Vu, \emph{New bounds on nearly perfect matchings in hypergraphs:
Higher codegrees do help}, Random Structures Algorithms
\textbf{17} (2000), 29--63.

\end{thebibliography}
\end{document}